\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=26mm,top=23mm,bottom=23mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{sea}{HTML}{006760}
\definecolor{ink}{HTML}{193A62}
\definecolor{copper}{HTML}{AF441F}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Eren Ercan},bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\providecommand{\link}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\resulthead}{\par\medskip\noindent{\large\bfseries Results}\par\smallskip}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\rowhead}{\toprule\textbf{Hypothesis}&\textbf{Conclusion}&\textbf{Proof}\\\midrule}

\title[Frustration-freeness on open chains]{Undecidability of frustration-freeness on open spin chains}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\hypersetup{pdftitle={Undecidability of frustration-freeness on open spin chains},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
The largest finite last length $L(d)$ of a frustration-free open chain eventually exceeds every computable function of the local dimension $d$. Its Turing degree is that of the halting problem. The all-length problem is co-recursively enumerable complete for one rational stoquastic nearest-neighbour projector repeated along the line. In the halting reduction every ring is frustrated and the open zero spaces have polynomial dimension. Every nonzero vector in them requires matrix product bond dimension at least $N^s$ for large lengths $N$, with $s$ prescribed in advance. Even with all lengths surviving, deciding whether polynomial bond dimension suffices is $\Sigma^0_2$-complete. Finite-dimensionality is undecidable for quadratic algebras over every field, even for monomial and difference relations that kill all words of exponent at least $1+\varepsilon$, for any prescribed $\varepsilon>0$.
\end{abstract}
\maketitle
\tableofcontents
\resulthead
{\small\noindent\begin{tabularx}{\linewidth}{@{}L{.303\linewidth}YL{.177\linewidth}@{}}
\rowhead
Open intervals, variable $d$ & All lengths survive exactly for nonhalting inputs & \link{main}{Thm.}\\
Finite last lengths & Eventual domination and Turing degree $\mathbf 0'$ & \link{degree}{Thm.}\\
Semigroups with zero & Undecidable finiteness even with arbitrarily small repetition threshold above one & \link{power}{Prop.}\\
Open zero spaces & Polynomial dimension, prescribed polynomial lower bound on every state's bond dimension & \link{growth}{Prop.}, \link{rank}{Thm.}\\
All open intervals survive & $\Sigma^0_2$-complete polynomial bond and growth tests & \link{undbond}{Thm.}\\
\bottomrule\end{tabularx}}

\section{The open interval}
Write $V=\C^d$. For an orthogonal projector $P$ on $V\otimes V$, let
\[
 G_N(P)=\ker\sum_{j=1}^{N-1}P_{j,j+1},\qquad
 L(d)=\max_{P:\,G_n(P)=0\ \mathrm{for\ some}\ n}\ \max\{N:G_N(P)\ne0\}.
\]
The summands are positive, so a vector in the kernel of the Hamiltonian must satisfy every local constraint. We take $G_1=V$. Contraction at the end shows that once a space vanishes, all subsequent spaces vanish.

Put $R=(\ker P)^\circ\subset(V^*)^{\otimes2}$. The annihilator of $G_N$ is the sum of all translates of $R$, whence
\[
                  G_N^*=\big(T(V^*)/(R)\big)_N .
\]
For fixed relation count the condition $G_N\ne0$ is closed on a Grassmannian by minors. Noetherianity makes $L(d)$ finite. Shiraishi \cite{Sh} gives this finite-test principle for general graph sequences and proves uncomputability using the square lattice. The product test on a line admits effective bounds by difference algebra \cite{Tower}. The unbounded ranks of general tensors leave room for a different answer.

\begin{theorem}\label{main}
Fix a positive rational $\varepsilon$ and an integer $s\ge1$. From a binary input $e$ to a fixed universal machine one can compute a rational projector $P$ for which
\[
           (\forall N\ge1)\ G_N(P)\ne0
           \quad\Longleftrightarrow\quad e\text{ runs forever}.
\]
The equations on pair amplitudes all have the form $u_{ab}=0$ or $u_{ab}=u_{cd}$. The off-diagonal entries of $P$ are nonpositive and all its entries belong to a fixed finite set. In this family the following hold simultaneously.
\begin{enumerate}
\item Closing the chain gives zero kernel for every $N\ge3$.
\item A word of length $n$ and period $p$ with $n/p\ge1+\varepsilon$ has zero amplitude in every zero state, also as a factor.
\item $\dim G_N\le C_e(1+N)^C$ with $C$ independent of $e$. For all sufficiently large $N$ each nonzero vector of $G_N$ has Schmidt rank at least $N^s$ at some cut between $N/3$ and $2N/3$.
\end{enumerate}
Consequently all-length survival is co-recursively enumerable complete. Finite-dimensionality of the associated quadratic algebras is recursively enumerable complete over every field in this presentation class.
\end{theorem}

A diagonal constraint permits an infinite walk as soon as a symbol recurs on a surviving path. For the equations here, testing a word entails testing every word obtained by pair substitutions. The proof uses this freedom to inspect longer and longer intervals. In particular the reduction needs neither boundary terms nor a prescribed starting configuration. The empty-kernel outcome requires eliminating words that begin halfway through an arbitrary computation.

\paragraph{Related constructions.}
Block presentations with checks on successive scales occur in the self-simulating word systems of OpenAI \cite[\S2]{OAI}. Uyar \cite{Uyar} uses two position counters to obtain an infinite finitely presented semigroup satisfying $x^2=0$. We use both ideas. Here the block lengths increase, and the test at depth $i$ reads a bounded computation of length $i$. We give the local implementation and both directions of the simulation. In particular we need a bound on the part of a finite interval lost at each end, and control of inverse substitutions through a computation with arbitrary workspace. The argument about powers concerns words in the semigroup. It makes no assertion of nilpotence for sums of words in its algebra.

\section{Words and the change of scale}\label{words}
A system $S$ consists of a finite alphabet, banned pairs, and undirected substitutions $ab\leftrightarrow cd$. On words of length $N$ join two vertices when one substitution in context takes one to the other. Call a word \emph{live} if its component contains no word with a banned pair. Every factor of a live word is live. The characteristic functions of the live components form a basis of $G_N$, since the equations make amplitudes constant within each component. This description works over any field. Equivalently, present a semigroup with absorbing zero by killing the banned pairs and imposing the substitutions. Its nonzero elements are the live components, and its contracted semigroup algebra with unit adjoined is the quadratic algebra above. Different positive lengths never become equal away from zero.

For the orthogonal projector take on each live two-letter component of size $m$ the block $I-J_m/m$, where $J_m$ has every entry one, and take identity on all other coordinates. In the construction each substitution preserves both sites' position labels. Only boundedly many other symbols are available at a position, so $m$ is bounded independently of the input.

Choose a power of two $r> \max(16,8/\varepsilon)$ and an integer $a=2s+2$. We construct systems $S_i$, $i\ge0$, using
\[
                 h=b+i,\qquad K=K_i=2^h,\qquad r\mid K .
\]
The effective choice of $b$ is given in Section~\ref{machine}. Each letter has a position $j\in\{0,\ldots,K-1\}$ and a colour $c\in\Z/r\Z$. Think of $cK+j$ as one position modulo $rK$. Neighbouring positions must increase by one in that cycle. A block runs from $j=0$ to $K-1$. Every substitution fixes the position and colour at each site. At level $i$ ban every pair if the machine has halted within $i$ steps, including an initial halt. This last instruction is a finite test at any specified level.

A block has bits encoding one letter of $S_{i+1}$, called its data. The letter has position $j'$ in a block of size $2K$, colour $c'$ and finitely many remaining fields. The encoding uses $h+1$ bits for $j'$ and a fixed number for the rest. We require
\begin{equation}\label{col}
                           c=j'\pmod r .
\end{equation}
This is tested by computation. For consecutive parent letters satisfying the position rule, their residues give exactly the sequence of colours needed below, including across the wrap at $2K$. All parent substitutions preserve these residues.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.93cm,y=.67cm,>=Stealth,font=\small]
\foreach \j/\l/\col in {0/x/sea,1/y/ink,2/z/sea}{
\pgfmathsetmacro{\start}{.2+5.3*\j}
\draw[\col,fill=\col!5,rounded corners=1.8pt] (\start,2.7) rectangle ++(5,1.15);
\node[\col] at (\start+2.5,3.26) {letter $\l$};
\draw[->,\col,thick] (\start+2.5,2.6)--++(0,-.62);
\foreach \k in {0,...,7}{\draw[\col,fill=\col!4] (\start+.625*\k,.86) rectangle ++(.625,.95);}
\draw[\col,thick] (\start,.55)--++(5,0);
\node[\col] at (\start+2.5,.15) {$K$ sites};}
\node[font=\bfseries,sea] at (4.89,1.33) {H};
\node[font=\bfseries,ink] at (5.81,1.33) {H};
\node[font=\bfseries,sea] at (12.36,1.33) {H};
\draw[copper,thick,->] (5.35,.8) --(5.35,-.76);
\draw[copper,fill=copper!4,rounded corners] (.2,-2.08) rectangle (10.5,-.9);
\node[copper] at (5.35,-1.48) {test $xy$ and a proposed move $xy\leftrightarrow uv$};
\draw[sea,fill=sea!4,rounded corners] (10.8,-2.08) rectangle (15.8,-.9);
\node[sea] at (13.3,-1.48) {unchanged};
\end{tikzpicture}
\caption{A letter at the next scale occupies one block. Two idle heads meet to inspect a parent pair. During the inspection one head owns both blocks, so no simultaneous test can change just one of their data fields.}
\label{fig:pair}
\end{figure}

\subsection*{The pair rules for heads}
To describe the local rules, we reuse $P$ as a role symbol. A site carries a role from $P,Q,H,A,B,D,E$, separate from the bits. An idle head is $H$ and a working head is $A$ or $B$ with a finite control state. Inside a block the complete list of allowed successions is
\[
 \begin{array}{c|ccccccc}
 \text{first}&P&H&Q&A&D&E&B\\\hline
 \text{next}&P,H,A&Q&Q&D&D&E,B&Q
 \end{array}
\]
At a block boundary the allowed pairs are
\[
 \{Q,H,B\}\times\{P,H,A\},\qquad
 \{A,D\}\times\{Q\},\qquad
 \{P\}\times\{E,B\}.
\]
Exclude $D$ at position zero and $E$ at position $K-1$. Any single-site ban can be imposed on every incident pair. We call a complete interval tiled when it decomposes into the following pieces of one or two blocks, where the bars are block boundaries:
\begin{equation}\label{tiles}
  P^*H Q^*,\qquad P^*A D^*\mid Q^K,\qquad
           P^K\mid E^*B Q^* .
\end{equation}
The first piece is ready, the other two are active. On a whole block the internal list permits just the five individual halves or single blocks displayed in \eqref{tiles}. The boundary list forces the mate of every half whenever that neighbouring block is fully present. In particular a legal interval contains a tiled middle after losing less than $2K$ at each end, provided it is long enough. Discard the incomplete blocks and then the unmatched halves. A legal circle is tiled without loss.

An idle head slides by $HQ\leftrightarrow PH$ inside its block and can freely set all auxiliary writable fields at its site. These operations leave data fixed. Thus every ready block of given data and labels can be put in a prescribed ready form. A computation starts by
\[
               H\mid H\ \longleftrightarrow\ A_{\rm start}\mid Q .
\]
At its successful end use $A_{\rm exit}\mid Q\leftrightarrow H\mid H$. The role changes for working steps are
\[
           AD\leftrightarrow PA,\qquad
           BQ\leftrightarrow EB,\qquad
           A\mid Q\leftrightarrow P\mid B ,
\]
with the appropriate states and writes for each directed step of the program. These are templates, not extra unconditional equations. A stationary write uses an unchanged neighbour in the same block, on the right unless at the last position. All instances preserve a complete tiling in both directions. In particular the only way to touch the exterior of a complete active piece with a role change is first to split that piece. There is no equation acting on the exposed end of a ready block that would need a missing neighbour for its inverse.

\section{A terminating local computation}\label{machine}
The following implementation detail is central. The equations can be followed backwards. A successful end can therefore be entered with any contents of the tape. We need a directed destination for \emph{every} active piece, even if no initialization produced it.

\begin{lemma}\label{compile}
The remaining fields and directed instructions can be chosen effectively, with a fixed number of symbols per position and colour, as follows.
\begin{enumerate}
\item Every active piece, with arbitrary writable fields and state, has a unique directed run to a banned head or to two ready blocks. The run only uses the two blocks.
\item Starting from any ready pair, launch rejects if either input data field is invalid, if \eqref{col} fails, or if the encoded pair $xy$ is banned at level $i+1$. Otherwise a command may propose any pair $uv$. The machine writes $uv$ if this is a single substitution of $xy$ in $S_{i+1}$, and keeps $xy$ in every other case. No output legality test precedes this write. It can also perform a designated identity command.
\item For the identity command there is an intermediate configuration
\[
                          U_\lambda(x)\mid W_\lambda(y),
                   \qquad \lambda\in\{0,1\}^{ah},
\]
reachable for every $\lambda$ on a valid unbanned pair. Each half depends only on its own letter and $\lambda$. The mixed configuration $U_\lambda(x)\mid W_\mu(y)$ rejects for $\lambda\ne\mu$. For equal indices its forward continuation checks the current input and returns it unchanged on success.
\item Writable fields are confined to the first $Ch$ sites of each block for a fixed integer $C$ apart from the role and finite control. One may take $b=|e|+b_0$ for a fixed effective $b_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We describe how to generate finite pair tables. At a given address outside an allotted field there is only its blank symbol. Address tests in generating the tables need not be performed by the moving head. For example, the generator recognizes the first and last cells of a window by comparing their addresses to its endpoints. We implement a fixed interpreter before specifying the program it will read.

\paragraph{Storage and sweeps.}
Use separate binary tracks for data, proposed data, the command type and tags, and a fixed finite collection for scratch, simulation and a clock. Give the controller read-only access to a header containing a program string $p$, the input $e$, the constants $b,C,r,a$ and the current $h$ in binary with lengths. Header bits are functions of address, common to the two blocks. They may equally be forced by single-site restrictions. The command type is read on the left. The tag uses the first $ah$ cells on a designated track of each block. A tape symbol from a fixed finite alphabet can be stored in a fixed number of bits.

The physical head moves in passes from one outer end to the other. Its control records the direction, phase and a bounded amount of information. The roles in \eqref{tiles} tell it which side it is on. Initialization walks to the left end, then sweeps to the right clearing scratch and setting the clock to all ones in the first $h$ left cells. It returns to the left. This initialization does not change the input tracks. The repeated passes implement an ordinary fixed deterministic interpreter. On each complete outward pass from the left end a borrow initialized to one subtracts one from the clock, least significant bit first. Underflow rejects. The clock track is disjoint from the simulated tracks and the latter never control the borrow. The return pass takes the head back to the left end. Branches out of the loop are taken at pass ends.

Here are further details of a sweep implementation. Regard the two windows of $Ch$ cells as one tape by skipping the intervening cells. A fixed universal one-tape machine can read the initial tracks, use a blank work track and write output tracks. Encode its state as a mark on a tape symbol. The next tape symbol and mark are functions of the old symbol and its two neighbours, using end sentinels. In an outward pass hold the last two symbols in finite control. Upon reading a new symbol store the result for the preceding cell on a temporary track at the current cell. At the last cell compute also its own result using the right sentinel. On the return pass write this result and then the delayed results, carrying one across the skipped cells. A finite flag counts marks up to two and detects attempts to cross a sentinel. Reject malformed simulations at the end of the pass. This implements one simulated step per round trip. The interpreter may use a coded finite transition table, found by scanning its program for the marked state and symbol. A fixed program on a linearly bounded tape incurs only polynomial time overhead for polynomially many steps. Several fixed tapes can also be represented on tracks by sweeps locating the heads and then writing the updates.

On success a final pass commits the indicated output and returns the working head to the join on the left, where it splits. A tag operation described below uses one more initialization and loop. In the directed control graph these stages occur in a fixed order. No repeated pass can enter its own initialization. Give a rejecting instruction to any undefined state and symbol combination, including an exit head in a wrong position. Travel to a specified position can always be implemented by a trip to an end and a monotone scan. A state encountered partway through an arbitrary pass reaches an end in finitely many steps. Thereafter each further full round in that loop decrements the clock or rejects, regardless of the tape contents. This proves termination and determinism even for arbitrary active pieces. Rejection is a single banned head state. Only one-step transitions of this hardware, written as undirected equations, are put into the pair table.

\paragraph{The test of a parent instruction.}
For clarity, first generate the system at parameter $h$ for an \emph{arbitrary string} $p$ in the header. To decide whether a proposed letter, ban or substitution occurs in this system, one needs the following operations.
\begin{enumerate}
\item Check the address and field formats, computing the required header and blank bits by position. Check the role and position lists and the rejecting head.
\item For a ban, also run the fixed universal input machine on $e$ for $h-b$ steps.
\item For a substitution, check the idle edits, the two joins, or a single transition of the fixed sweep controller, in either orientation. Compare all unchanged fields as well.
\end{enumerate}
In the last test an interpreter step is itself implemented by the controller above. Its physical transition table is fixed even when $p$ varies. No operation in this list executes the program in the header. In particular a test of a substitution does not ask whether its target is banned. An edge into a banned word has to be retained.

Now take $p$ to be the program which reads its header, including the string in the program field as data, and applies this list with $h+1$ in place of $h$, passing that same string as the next program field. It checks the two current data codes and their colours, tests the parent ban, and on valid input compares the proposed pair with the current pair by the substitution test. An ill-formed or unsuccessful proposal is ignored. The program is finite because the preceding list was specified with a string argument independent of its meaning. This gives a direct implementation of the iteration.

\paragraph{Independent copies at the join.}
For the identity command, first copy the left tag to the right tag, ignoring the original right tag. A loop over the $ah$ positions suffices, using a binary index and scans. Clear every other auxiliary track to a fixed pattern, retaining the identity command, and enter a designated state on the left of the join. This gives $U_\lambda(x)\mid W_\lambda(y)$, with the original data and the two equal tags. From this state a fresh initialization preserves both tags and starts a comparison. A mismatch rejects. If they agree, check the current data and colour and the parent ban as before, and commit the identity. The comparison is a separate entry to the interpreter, distinguished by a fixed input flag set by the control. In particular its initialization does not copy the left tag again. The normal proposal branch can bypass the entire copying stage.

\paragraph{Effective bounds.}
All variable-length inputs to these programs are a fixed number of strings of $O(h)$ bits. The bounded run on $e$ uses at most $|e|+h+O(1)$ cells of a fixed machine. Addresses have $h+O(1)$ bits, and the comparisons and header computations require only addition, multiplication, bit extraction and scans of these strings. A fixed number of linear arrays suffices, with polynomially many steps. To choose the constants, use arrays of length a fixed multiple of $h$ for each integer, string and simulated tape, reserving $h$ bits each for the encodings of the fixed parameters, including $C$ and $p$. The tests involving $C$ compute endpoints such as $C(h+1)$ in binary. They never need an array of that length. Thus one can sum the linear storage bounds, including the fixed interpreter overhead, to choose $C$ before imposing $\log_2 C+1\le h$. One may pad each of the two windows. With $C$ fixed, scanning even the padded windows takes polynomially many simulated steps. Choose $b_0$ large enough that all constants fit, $r\mid 2^{b_0}$, $Ch<2^h$ and the polynomial bound for each initialized loop is less than $2^h-1$ for $h\ge b_0$. These are effective inequalities, for example by bounding the ratio of successive polynomial values by $3/2$ from an explicit point on. With $b=|e|+b_0$ the initialized programs always finish before underflow. All extra storage is on bounded tracks in the two windows. This proves the lemma.
\end{proof}

\section{Survival in both directions}\label{surv}
For a tiled interval normalize each active piece by its directed run. If any run rejects, normalization fails. Otherwise the result consists of ready blocks. Read their data to obtain a word one level higher. In the next lemma assume the halt ban is off at the lower level.

\begin{lemma}\label{sim}
Every live parent word lifts to a live interval by concatenating its ready encodings with the colours in \eqref{col}. Conversely a live tiled interval of at least two blocks normalizes to a live parent word. If the parent word dies, the ready encoding dies in any exterior context. Substitutions between parent words can be performed on their ready encodings as long as the current pair passes the input test.
\end{lemma}

\begin{proof}
Call a tiled interval good when normalization succeeds and yields valid codes of the correct colours forming a live word. The condition entails the local position and role lists at the lower level, which we include in the definition. A good word contains no ban. In fact its directed runs cannot start at a rejecting head.

We check preservation of goodness under a single equation in either direction. An idle edit leaves the decoded word unchanged. An internal working step joins two configurations with the same directed destination, by determinism and termination. The same applies at an exit, including when an inverse exit introduces arbitrary workspace. At a launch, the directed result is the current pair or a parent neighbour of that pair. Since liveness is constant on components, either choice preserves it. For an inverse launch the two recovered inputs may initially be unknown. Their forward launch succeeds since the active piece has a successful destination. The initialization guarantee of Lemma~\ref{compile} therefore validates the recovered data and colours and connects them to the decoded output by at most one parent substitution. This proves the inverse implication as well. At all these steps the other active pieces have unchanged destinations. The tiling rules ensure that the same argument applies to equations touching the first or last block. The component of a good word thus misses every ban. A ready lift of a live parent is good.

Conversely a live tiled word can be run to ready form using only its own bonds. In ready form slide two heads to any chosen join and launch. This detects any invalid letter, colour or banned pair, since there are at least two blocks. To follow a parent edge, first set its proposal fields by the idle edits. After splitting, the two ready blocks have the new data, with unchanged colours. Thus any finite path to a parent ban can be followed up to the first rejection or until one further launch rejects. The argument uses no exterior bond and remains valid in a fixed context.
\end{proof}

Let $n$ be the length of a live interval. As soon as $n\ge6K_i$, trimming and normalizing produce a live parent of length $m$ with
\begin{equation}\label{loss}
               n/K_i-4<m\le n/K_i .
\end{equation}
In particular unbounded lengths at level $i$ imply unbounded lengths at level $i+1$. If the computation halts at time $T$, level $T$ has no live word of length two. Thus level zero has bounded live lengths. Conversely, from one letter at any depth $t$ reached before or at the first halt, Lemma~\ref{sim} gives a live word of length
\begin{equation}\label{prod}
                 D_t=\prod_{i=0}^{t-1}K_i=2^{bt+t(t-1)/2}.
\end{equation}
A single letter survives even at the halting level. This proves the equivalence in Theorem~\ref{main}. Searching the finite rank tests enumerates failure. The same search by components works over every field, proving the completeness assertions.

For a nonzero amplitude on a circle, its cyclic component must miss every ban. The position labels require a multiple of $rK_i$ sites. The decomposition is cyclic and has at least $r$ blocks. Directed normalization and the simulation of each successive parent edge therefore give a live circle of length divided by $K_i$, including the test across the last join. This strictly decreasing iteration is impossible.

\begin{theorem}\label{degree}
The function $L$ has Turing degree $\mathbf 0'$ and eventually exceeds every total computable function. Eventual domination already holds for the maximum finite length among the monomial and difference presentations, over any field.
\end{theorem}

\begin{proof}
A bound on $L$ decides halting by testing the first length beyond the bound for the projector in Theorem~\ref{main}. For the other direction, $L(d)\ge n$ holds precisely if for some $m>n$ and some relation space we have $G_n\ne0$ and $G_m=0$. At fixed $m,n,d$ this is a finite decision by elimination over $\C$, using rank conditions on a matrix of relation generators. A halting oracle decides the existential search over $m$. The finite cutoff then lets us find $L(d)$ by successive queries.

For eventual domination, choose a fixed program computing a given total $f:\N\to\N$. On the binary input $j$ let it spend more than
\[
                   1+\max_{k\le 2^{(j+1)^2}} f(k)
\]
steps and then halt. The universal input $e_j$ has length $O_f(1+\log(j+1))$. The alphabet size is at most a fixed multiple of $2^{|e_j|+b_0}$, hence at most $2^{j^2}$ for every sufficiently large $j$. If the halting time is $T$, the finite last length is at least $D_T\ge T$. For $2^{j^2}\le d<2^{(j+1)^2}$ add unused letters, banning every pair involving one of them. This preserves all lengths above one and proves the claim.
\end{proof}

The construction also gives an instance of incompleteness on the line. Apply it to the input which searches for a ZFC proof of a contradiction. The finite tables, termination estimates and lifting and trimming arguments formalize in ZFC by induction on words, sweeps and levels. If ZFC is consistent, the resulting chain survives every length and ZFC cannot prove that assertion, by the second incompleteness theorem. Equivalently, one can use just the component formulation with natural numbers throughout.

\section{Repetitions and growth}\label{powers}
A positive integer $p<n$ is a period of a word $w$ of length $n$ if $w_j=w_{j+p}$ for $1\le j\le n-p$. No minimality condition is imposed.

\begin{proposition}\label{power}
No live word has a period $p$ with $n/p\ge1+\varepsilon$. In particular, taking $\varepsilon\le1$ makes every element of the presented semigroup square to zero. Even under this restriction finiteness is recursively enumerable complete.
\end{proposition}
\begin{proof}
One repeated site forces $rK_i\mid p$. Trim to the tiled middle. Its whole blocks at displacement $p'=p/K_i$ agree whenever both occur. The role pattern of a whole block specifies whether it is ready, a left half or a right half. In the latter two cases the mates are both retained and agree too, since they are at the same displacement. Consequently normalization gives the same parent symbol at the two places. The new ratio satisfies
\[
                        m/p'>n/p-4/p'.
\]
At every step $p'\ge r$ and the period decreases by a factor at least two. In any finite sequence of steps the total loss is less than or equal to $8/r<\varepsilon$, summing from the last period backwards. Thus $m>p'$ throughout and each new period is a genuine repetition. This would give an infinite descent of positive integers. Every nonzero element is represented by a live word, and distinct lengths give distinct elements. The semigroup assertion follows.
\end{proof}

\begin{proposition}\label{growth}
The dimensions in Theorem~\ref{main} are at most $C_e(1+N)^C$ for a fixed effective $C$.
\end{proposition}
\begin{proof}
Let $H_i(n)$ count live components. The growth exponent in this proposition need not equal the window constant of Lemma~\ref{compile}. Any legal fragment of at most $6K_i$ sites has at most $K_i^u$ possibilities, for one constant $u$ independent of $e,i$. Indeed its initial position and colour fix all labels. Each of a bounded number of blocks has at most one head with bounded control and a bounded number of runs of roles. The other writable cells number $O(h)$ per block and have a fixed alphabet. This bound also covers single letters.

For $n\ge6K_i$ record the two discarded ends, including their lengths, and the component of the normalized parent word. These records distinguish components. If the records agree, put the two interiors in ready form and follow a parent path between them. Each step lifts within the interior, and idle edits match the final ready tapes. Thus for an enlarged fixed $u$,
\[
          H_i(n)\le K_i^u\max_{n/K_i-4<m\le n/K_i}H_{i+1}(m).
\]
Stop at the first smaller interval. Along any such iteration ending at depth $t$, $D_t\le N$ and $K_t=2^tK_0\le NK_0$. The product of the bounds, including the terminal one, is at most $(K_0N^2)^u$.
\end{proof}

\section{Schmidt rank of every surviving state}\label{schmidt}
The polynomial bound counts components. Within one component the amplitudes can already impose a large matrix rank.
\begin{theorem}\label{rank}
For all sufficiently large $N$, each nonzero vector in $G_N$ has a coefficient matrix at a cut in $[N/3,2N/3]$ containing a nonzero scalar multiple of an identity matrix of order at least $N^s$.
\end{theorem}
\begin{proof}
Fix a word of nonzero amplitude $\alpha$. Repeatedly trim and normalize it, recording both discarded ends at every level. Write $n_i$ for the lengths with $n_0=N$. Continue while $n_i\ge 60K_i$, and stop at depth $t$. Then $n_t>56$ for $t\ge1$. Measured in the original sites, each discarded side has total length less than
$2\sum_{j=1}^tD_j<4D_t$. Choose a join near the middle of the last word. Since $n_tD_t\le N$, its position on returning to original sites is within $5D_t<N/6$ of the centre.

Start with that word split at the chosen join. On descending one level, encode every letter in ready form and restore the fixed discarded ends. At the join replace the two adjacent ready blocks by the intermediate pair of Lemma~\ref{compile}, using the identity command. The left half may be chosen using just the left parent letter and a tag $\lambda$, and similarly on the right. Split the lower word at the same join between blocks. Repeat at that very join down to level zero, choosing one tag per level. The length of every discarded end is fixed, so the construction makes a row word and a column word separately from their respective lists of tags.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.9cm,y=.66cm,>=Stealth,font=\small]
\foreach \yt/\cellspan/\lt/\rt in {4.5/5.8/{x}/{y},2.6/5.8/{U_\lambda(x)}/{W_\mu(y)},.7/3.15/{U_\rho(x')}/{W_\sigma(y')}}{
\draw[sea,fill=sea!6,rounded corners] (7.8-\cellspan,\yt) rectangle (7.8,\yt+1.06);
\draw[ink,fill=ink!5,rounded corners] (8.2,\yt) rectangle (8.2+\cellspan,\yt+1.06);
\node[sea] at (7.8-\cellspan/2,\yt+.53) {$\lt$};
\node[ink] at (8.2+\cellspan/2,\yt+.53) {$\rt$};}
\foreach \x in {5,11}{\draw[->,thick] (\x,4.42)--(\x,3.73);}
\draw[->,thick] (6.9,2.5)--(6.35,1.85);
\draw[->,thick] (9.1,2.5)--(9.65,1.85);
\draw[copper,densely dashed,thick] (8,.23)--(8,5.97);
\node[copper] at (8,6.32) {one cut};
\node[sea] at (3.02,1.24) {ready blocks};
\node[ink] at (13,1.24) {ready blocks};
\node at (8,-.22) {survival requires $\rho=\sigma$ and $\lambda=\mu$};
\end{tikzpicture}
\caption{At each finer scale, $x',y'$ are the two letters immediately next to the same cut. The two new tags are compared before the previous test can be read at the coarser scale.}
\end{figure}

Equal lists give words in the original component. Indeed the identity check can be run back to ready form, and each path within a live parent component lifts in the recorded context. At each stage the original normalization can be reversed after matching the idle fields. For unequal lists consider the first mismatch encountered when moving up from the finest level. Every earlier matching test either detects a ban already or returns its two current letters unchanged. The mismatch rejects. Formally, death of the mixed word at one level implies death of its finer encoding by Lemma~\ref{sim}, after the matching identity test. This induction also covers inconsistent position labels, which give immediate bans. Hence the indicated submatrix has diagonal $\alpha$ and zero off the diagonal. This proves in particular that all its row and column choices are distinct.

Its order is $\prod_{i<t}2^{a(b+i)}=D_t^a$. The stopping condition and the discarded ends give $N<(60K_t+8)D_t\le68K_0D_t^2$. Since $a=2s+2$, this suffices for $N^s$ once $N$ is large. A matrix product representation factors the coefficient matrix through the bond at each cut, so its maximal bond dimension has the same lower bound.
\end{proof}

\section{Polynomial bond dimension and polynomial growth}\label{poly}
Let $B_-(N)$ and $B_+(N)$ be the minimum and maximum, over nonzero states in $G_N$, of the least bond dimension in an open matrix product representation. The matrices can depend on site and length and have arbitrary complex entries. We use
\[
                    H(N)=1+\sum_{j=1}^N\dim G_j
\]
for cumulative growth of the quadratic algebra. For the associated semigroup this counts nonzero words modulo equality, with one extra unit. Successive matrix rank factorizations give a matrix product representation with successive bond sizes equal to the cut ranks. Indeed a basis of the left support at each cut expands in the preceding basis tensored with the next site. Since this left support is in $G_j$, whenever every length survives we have
\[
                     B_-(N)\le B_+(N)\le H(N).
\]

\begin{theorem}\label{undbond}
Each of the following tests is $\Sigma^0_2$-complete: existence at every length of a nonzero zero-energy state with a common polynomial bound on bond dimension, a common polynomial bound for every zero-energy state, and polynomial growth of the associated quadratic algebra. In the first two tests require survival at every length. Hardness holds simultaneously with all open lengths surviving, all rings of length at least three frustrated, the pair equations of Theorem~\ref{main}, and
\[
                         H(N)\le N^{O(\log\log N)}.
\]
In negative instances of the reduction $B_-(N)$ eventually exceeds every polynomial.
\end{theorem}

Here $\Sigma^0_2$ means predicates of the form $\exists k\,\forall n\,D(e,k,n)$ for a computable predicate $D$. For rational projectors all three tests have this upper bound. Use $(N+1)^k$ as the proposed bound. At each fixed $N$ the bond tests are decidable by elimination over $\C$ applied to the finite linear system and minors of the flattenings. The growth test uses finite linear algebra. Polynomial growth here is equivalent to finite Gelfand--Kirillov dimension, by the definition using the limsup of $\log H(N)/\log N$. For monomial and difference algebras this also works over any field by component counting.

\begin{proof}[Proof of hardness]
Use the input machine as an enumerator of events and omit the halt ban. A halted enumerator produces no further events. Let $E_e(h)$ count events during its first $h$ steps, at most one per step, and set
\[
               d_h=1+\min\{E_e(h),\lfloor\log_2 h\rfloor\}.
\]
Replace the tag length by $h d_h$ and the window length by $Chd_h$. The finite table generator can compute $d_h$ directly. To test the next table the program runs the fixed event machine for $h+1$ steps on the header input. This uses $O(h)$ storage and polynomial time and is independent of the meaning of the header program. The bounds in Lemma~\ref{compile} still apply with the enlarged windows: the largest window is $O(h\log h)$, the address tests use binary endpoints, and a polynomial number of rounds still fits the clock. As before $b_0$ is chosen large enough. The new systems have no halting level, so every open length survives. The cyclic descent still excludes every ring.

Let $t=t(N)$ be the stopping depth in Theorem~\ref{rank}. We have $D_t\le N\le68K_0D_t^2$, so $t=\Theta(\sqrt{\log N})$ for fixed input. The identity minor and the counting proof give, with $h_i=b+i$,
\begin{equation}\label{speed}
  \sum_{i<t}h_i d_{h_i}\ \le\ \log_2 B_-(N)\ \le\ \log_2 H(N)
   \ \le\ O\left(\log(N+1)+\sum_{i\le t+2} h_i d_{h_i}\right).
\end{equation}
Indeed a discarded fragment costs $O(h_i d_{h_i})$ bits. Any depth $j$ used by counting a length at most $N$ has $D_j\le N$, and $N<(60K_t+8)D_t<D_{t+2}$ for sufficiently large $t$. Summing the dimensions costs another $O(\log(N+1))$ bits. This proves the stated upper bound. Finitely many events give a polynomial bound on $H$. Infinitely many give $d_h\to\infty$, so even the last half of the terms on the left of \eqref{speed} give $\omega(\log N)$.

For a predicate $\exists k\,\forall n\,D(e,k,n)$, compute at stage $m$ the least $k\le m$ passing all tests through $n=m$, with default $m+1$. Emit an event whenever the value changes. These stages take finite time, with no bound required on their duration. The values are nondecreasing and become constant exactly when a witness exists. Thus finitely many events capture every $\Sigma^0_2$ predicate.
\end{proof}

\paragraph{Further growth bounds.}
The event construction also prescribes arbitrarily slow upper bounds above polynomial growth. The companion paper \cite{Nil} gives this consequence for semigroups with the power restriction of Proposition~\ref{power}, together with a separate construction in which every square matrix over the positive algebra is nilpotent.

\begin{question}
Can undecidability on open intervals be achieved with $\dim G_N=O(N)$?
\end{question}

\end{document}